\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.045in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{18,70,92}
\usepackage[hidelinks]{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Radial regularity and multiplicative rigidity of integer sets},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\ind}{\mathbf 1}

\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\dif}{\mathbin{\triangle}}
\newcommand{\scale}{\mathcal L}

\dedicatory{\upshape This is the twenty-seventh paper in the series \emph{Complex Geometry of Integers}.}
\title[Radial regularity and multiplicative rigidity]{Radial regularity and multiplicative rigidity\\ of integer sets}
\begin{document}
\begin{abstract}
For a set $A$ of positive integers and an integer $b\ge2$, let
$D(s)=\sum_{n\in A}(e^{-ns}-e^{-bns})$ for $s>0$.
Every finite limit of $D$ at zero is a nonnegative integer.
An approximation $D(s)=k+as+o(s^2\log(1/s))$ holds exactly when
$A$ differs in finitely many places from a union of $k$ disjoint
geometric progressions of ratio $b$. At the critical order
$O(s^2\log(1/s))$ we express the limsup of the normalized absolute error
in terms of the mean total squared deviation within groups of integers
at successive scales. This gives optimal gap constants for odd
and even $b$. For $b=2$, if there are infinitely many twin-prime
centres, the limsup of the normalized absolute error is at least
$432/\log 2$. The proof uses residue restrictions at three consecutive
scales.
\end{abstract}
\maketitle
\section{The radial criterion}\label{intro}

\noindent\textbf{Two sets with the same first-order data.}
Consider the two sets of positive integers
\[
 A=\{3\cdot2^j,5\cdot2^j:j\ge0\},\qquad
 B=\{4\cdot2^j-1,4\cdot2^j+1:j\ge0\}.
\]
At each level the two rows have the same number of elements and the
same sum. Doubling carries each pair in the first row to the next
pair. In the second row it misses both points at the next level.
\[
\begin{array}{c|ccccc}
j&0&1&2&3&4\\ \hline
A&(3,5)&(6,10)&(12,20)&(24,40)&(48,80)\\
B&(3,5)&(7,9)&(15,17)&(31,33)&(63,65)
\end{array}
\]
For $E\subseteq\N=\{1,2,\ldots\}$ and an integer $b\ge2$, put
\begin{equation}\label{def}
 F_E(s)=\sum_{n\in E}\ee^{-ns},\qquad
 D_E(s)=F_E(s)-F_E(bs),\qquad \scale(s)=s^2\log(1/s).
\end{equation}
All limits at zero are along $s>0$, and $\log$ is natural.
For $b=2$ the first row telescopes. The second gives the extremal
example of Section~\ref{cost}. In particular,
\begin{align*}
 D_A(s)&=\ee^{-3s}+\ee^{-5s}=2-8s+O(s^2),\\
 D_B(s)&=2-8s-\frac{3}{\log 2}\scale(s)+O(s^2).
\end{align*}
The two functions have the same limit and slope. Their coefficients
at scale $\scale(s)$ distinguish the two sets.

We now let $A$ be arbitrary and write $F=F_A$, $D=D_A$.
With $q=\ee^{-s}$, the function $D$ is the ordinary generating
series of $\ind_A-\ind_{bA}$ along the radius $0<q<1$.
A single progression $\{c b^j:j\ge0\}$ contributes just $\ee^{-cs}$
to $D$. Theorem~\ref{main} gives a converse. Theorem~\ref{sharp}
quantifies the smallest possible error for a set with infinitely
many failures of dilation. Theorem~\ref{exact} computes that error
from the squared deviations inside groups of nearby integers.

\newpage

\begin{theorem}\label{main}
If $D$ has a finite limit $k$ at zero, then $k\in\Z_{\ge0}$.
The following conditions are equivalent.
\begin{enumerate}
\item There are real numbers $k,a$ such that
$D(s)=k+as+o(\scale(s))$.
\item The symmetric difference $A\dif bA$ is finite.
\item After finitely many changes, $A$ is a finite union of disjoint
progressions $\{c_i b^j:j\ge0\}$ with $c_i\in\N$.
\end{enumerate}
The number of progressions is $k$. In this case $D$ is a finite sum
of exponentials, with coefficients in $\{-1,1\}$ after cancellation.
\end{theorem}

The next assertion specifies the gap between a finite sum and every
other possibility. Put
\begin{equation}\label{constants}
 v_b=\begin{cases}1/2& b\ \text{odd},\\2&b\ \text{even},\end{cases}
 \qquad C_b=\frac{(b^2-1)v_b}{2\log b}.
\end{equation}

\begin{theorem}\label{sharp}
Suppose $A\dif bA$ is infinite. For all real $k,a$,
\begin{equation}\label{gap}
 \limsup_{s\downarrow0}\frac{|D(s)-k-as|}{\scale(s)}\ \ge C_b .
\end{equation}
If the limsup is finite, the same bound holds with numerator
$k+as-D(s)$. For every $b$ there is a set with $k=2$ for which
the signed quotient tends to $C_b$.
\end{theorem}

Two features account for the scale in \eqref{gap}. Near a frequency
of size $b^j$, cancellation can preserve both the number and the sum
of nearby integers. The first unavoidable discrepancy in a
nontrivial group of distinct integers then occurs in its second
moment. There are about $\log(1/s)/\log b$ contributing scales.
In the examples giving equality the two integers at each scale are
as close as the parity of their prescribed sum permits.

The Hardy--Littlewood high indices theorem and the quantitative
version in Hal\'asz \cite[Theorems~1 and~2]{Halasz} concern
Abel sums with Hadamard gaps. In our problem a finite limit gives
a bound on the number of points in a multiplicative interval.
Ratios of consecutive points may still tend to one along a
subsequence. Results on regularly log-periodic functions, such as
Kevei's Laplace--Stieltjes theorem \cite[Theorem~1]{Kevei},
relate multiplicative scaling to asymptotics of transforms.
Here the data consist of one dilation difference. We use
integrality to pass from scaling limits to exact relations between
successive finite sets.

Section~\ref{limits} identifies all possible limits of rescaled
counting measures. Section~\ref{kernels} constructs test functions
that recover moments even at nearly coincident frequencies.
Section~\ref{annuli} shows that the groups of frequencies persist
at every larger scale. Section~\ref{cost} identifies the exact normalized error in
Theorem~\ref{exact} and derives the sharp bound.
We finish with an application to twin-prime centres.

\section{Limits on a multiplicative scale}\label{limits}

For $X>0$ write $\mu_X=\sum_{n\in A}\delta_{n/X}$ on $(0,\infty)$.
We use vague convergence, tested against continuous functions
of compact support. A point measure may have multiplicities.

\begin{lemma}\label{blowup}
If $D(s)\to k$ is finite, then $\#(A\cap[X,bX])$ is bounded
uniformly in $X>0$. Every sequence $X\to\infty$ has a subsequence
on which $\mu_X$ converges to a measure of the form
\[
 \mu=\sum_{\nu=1}^{k}\sum_{j\in\Z}\delta_{x_\nu b^j},
 \qquad 1\le x_\nu<b.
\]
Here $k$ is a nonnegative integer. Repetitions among the $x_\nu$
are allowed. If $k=0$ then $A$ is finite.
\end{lemma}
\begin{proof}
Each $n\in A\cap[X,bX]$ contributes at least
$\min_{1\le u\le b}(\ee^{-u}-\ee^{-bu})>0$ to $D(1/X)$.
This proves the bound for large $X$, and bounded $X$ causes no
difficulty. Local bounds on the number of atoms give subsequential
compactness by diagonal extraction on compact intervals. Every
limit is a locally finite counting measure since only boundedly many
atoms can approach any compact interval.

For every $t>0$ the limit satisfies
\[
 \int(\ee^{-tx}-\ee^{-btx})\,\dd\mu(x)=k .
\]
Indeed the integrand is $O_t(x)$ at zero and $O(\ee^{-tx})$
at infinity. Summing on intervals $[b^j,b^{j+1}]$ gives uniform
tail bounds, also for the derivative in $t$ on compact subintervals
of $(0,\infty)$. Differentiating shows that $x\,\dd\mu$ and
$x\,\dd((x\mapsto bx)_*\mu)$ have identical Laplace transforms.
Multiplying these measures by $\ee^{-x}$ and pushing forward under
$x\mapsto\ee^{-x}$ gives finite measures on $[0,1]$ with identical
polynomial moments. They coincide by uniform polynomial
approximation. Thus $\mu$ is invariant under dilation by $b$.

Each atom in $[1,b)$ now contributes an entire two-sided orbit.
The integral over one orbit telescopes to one. This gives the
formula and proves integrality. If $A$ were infinite we could take
$X\in A$ tending to infinity, retaining an atom at one in any
subsequential limit.
\end{proof}

In particular every limiting measure has mass $k$ on every
half-open interval $[u,bu)$, $u>0$. Along a subsequence with
$\mu_X\to\mu$, we also have $\mu_{bX}\to\mu$, by dilation invariance.

\section{Local moments from the real axis}\label{kernels}

We use the following estimate with $a_n=\ind_A(n)-\ind_{bA}(n)$.
Its constants require a gap only at the two ends of the interval.

\begin{lemma}\label{test}
Let $|a_n|\le1$ and suppose $S=\{n\ge1:a_n\ne0\}$ has at most
$M$ elements in each interval $[x,2x]$, $x>0$. Suppose that
\[
 P(s)=\sum_{n\ge1}a_n\ee^{-ns}=p(s)+O(\scale(s))
\]
for a polynomial $p$ of degree at most one. Fix a closed interval
$I=[u,v]\subset(0,\infty)$ and $\delta>0$. Whenever $X\ge2$ and
$\operatorname{dist}(S/X,\{u,v\})\ge\delta$, one has
\begin{equation}\label{moment}
 \sum_{n/X\in I}a_n n^\ell=O(X^{\ell-2}\log X)
 \qquad(\ell=0,1,2).
\end{equation}
The constants are uniform in $X$. If the coefficients are integers,
the first two sums vanish for all sufficiently large such $X$.
\end{lemma}

\begin{proof}
We may assume there is at least one point in $(S/X)\cap I$.
On the slit plane $|\arg z|<\pi$, with principal square root, set
\[
 B_X(z)=\prod_{t\in(S/X)\setminus I}
 \sigma_t\frac{\sqrt z-\sqrt t}{\sqrt z+\sqrt t},
 \qquad
 \sigma_t=\begin{cases}1&t<u,\\-1&t>v.\end{cases}
\]
Each factor has modulus at most one. On compact subsets its
difference from one is $O(\sqrt t)$ for small $t$ and
$O(t^{-1/2})$ for large $t$. The bound on dyadic intervals gives
normal convergence with uniform tail bounds. On $I$ every factor
is positive. The tails have bounded sums of negative logarithms,
and the remaining bounded number of factors are uniformly separated
from zero by the endpoint gap. Thus $\inf_I B_X$ has a positive
lower bound. Cauchy's estimates for $B_X$, followed by
differentiation of its reciprocal on $I$, bound all fixed real
derivatives of $1/B_X$ there.

Interpolate $x^\ell\exp((\log x)^2)/B_X(x)$ at the distinct
points of $(S/X)\cap I$ by a polynomial $L_X$ of degree less than
their number. This number is bounded in terms of $I,M$. Each
Newton divided difference of order $j$ is bounded by the supremum
of the $j$th derivative divided by $j!$. Consequently all monomial
coefficients are bounded even when nodes approach each other.
The function
\[
 \Phi_X(z)=\exp(-(\operatorname{Log}z)^2)\, B_X(z)L_X(z)
\]
equals $t^\ell$ at the interior nodes and zero at the exterior ones.
On closed subsectors it decays faster than every power at both
ends, uniformly in $X$.

Write $\widehat\Phi_X(w)=\int_0^\infty\Phi_X(x)x^{w-1}\,\dd x$.
This entire function is $O(\exp(-3\pi|\Im w|/4))$ on each fixed
vertical strip. Indeed rotate the positive ray to angle
$3\pi/4$ or $-3\pi/4$ with the sign of $\Im w$.
The logarithmic Gaussian makes the connecting arcs negligible.
Stirling's formula gives exponential decay of
$\widehat\Phi_X/\Gamma$ on the same strips. Define
\[
 \psi_X(t)=\frac{1}{2\pi\ii}
   \int_{\Re w=c}\frac{\widehat\Phi_X(w)}{\Gamma(w)}t^w\,\dd w
 \quad(c>0).
\]
Moving the line to either side gives
$|\psi_X(t)|\le C_H\min(t^H,t^{-H})$ for each $H>0$.
The gamma integral on the original line and Mellin inversion
\cite[\S\S2.5, 5.11]{DLMF} give
\begin{equation}\label{mellin}
 \Phi_X(x)=\int_0^\infty \ee^{-xt}\psi_X(t)\,\frac{\dd t}{t}.
\end{equation}
Absolute convergence for the interchange follows by integrating
$t^{c-1}\ee^{-xt}$ first. The right side is smooth up to $x=0$.
Flatness there implies that every nonnegative integral moment
of $\psi_X(t)\,\dd t/t$ vanishes.

We may sum \eqref{mellin} at $x=n/X$ because
$\sum_{n\ge1}\ee^{-nt/X}\le X/t$. We obtain
\[
 X^{-\ell}\sum_{n/X\in I}a_n n^\ell
 =\int_0^\infty \psi_X(t)\big(P(t/X)-p(t/X)\big)\,\frac{\dd t}{t}.
\]
For all $s>0$ the difference is $O(s^2(1+|\log s|))$, using
exponential decay of $P$ at infinity. The uniform bound on
$\psi_X$ with $H=4$ gives $O(X^{-2}\log X)$ for the integral.
This proves \eqref{moment}. The integer assertion follows since
the bounds for $\ell=0,1$ tend to zero.
\end{proof}

\section{Persistence of the groups of integers}\label{annuli}

Assume from now on that
\begin{equation}\label{bounded}
 D(s)=k+as+O(\scale(s)),\qquad k>0.
\end{equation}
By Lemma~\ref{blowup} both $A$ and $bA$ have bounded counts on
dyadic intervals. Lemma~\ref{test} applies to their signed difference.

\begin{proposition}\label{groups}
There exist $u>0$, an integer $J\ge1$, distinct numbers
$c_i\in(u,bu)$ and positive integers $m_i$ for $1\le i\le h$,
with $\sum_i m_i=k$, such that for every $j\ge J$ the points of
$A$ in $[u b^j,u b^{j+1})$ are precisely the distinct integers
\begin{equation}\label{offset}
 c_i b^j+d_{ij\ell}\qquad(1\le i\le h,\ 1\le\ell\le m_i).
\end{equation}
For each $i,j$,
\[
 \sum_{\ell} d_{ij\ell}=0,\qquad
 \sum_{\ell} d_{ij\ell}^2=O(j).
\]
\end{proposition}
\begin{proof}
Write $\nu_j=\mu_{b^j}$. Choose a subsequential limit $\nu$
and denote its number of distinct orbits by $h$. Choose $u>0$ so that neither $u$ nor $bu$ is
an atom of $\nu$. Let $x_1,\ldots,x_h$ be its distinct atoms
in $[u,bu)$ with multiplicities $m_i$. Fix $r>0$ so small that
\[
 K_i=[x_i-r,x_i+r]\ \subset\
 I_i=[x_i-3r,x_i+3r]\ \subset (u,bu)
\]
and the intervals $I_i$ are disjoint.

\smallskip
\noindent\emph{Uniform gaps at the endpoints.}
Call $j$ good if $\nu_j(K_i)=m_i$ for every $i$.
For every sufficiently large good $j$, both $\nu_j$ and
$\nu_{j+1}$ have no points in the compact set
\[
 B=[u,bu]\setminus\bigcup_i (x_i-2r,x_i+2r).
\]
Otherwise take a violating subsequence with $\nu_j\to\lambda$.
Then $\nu_{j+1}\to\lambda$ as well. Each closed $K_i$ retains
at least $m_i$ atoms counted with multiplicity. These already
exhaust $[u,bu)$ by Lemma~\ref{blowup}. Also $bu$ has zero mass
since $u$ does. A point in $B$ would persist along a further
subsequence, which is impossible. In particular there is a fixed
empty neighbourhood on both sides of every endpoint of every
$I_i$ for these two measures.

\smallskip
\noindent\emph{Propagation to all later scales.}
For a large good $j$ apply Lemma~\ref{test} on each $I_i$ at
$X=b^{j+1}$. The two point measures compared are $\nu_{j+1}$
and $\nu_j$. We obtain
\[
 \int_{I_i}x^\ell\,\dd(\nu_{j+1}-\nu_j)(x)=
 \begin{cases}
 0&\ell=0,1,\\
 O((j+1)b^{-2(j+1)})&\ell=2.
 \end{cases}
\]
Consequently
\[
 E_j=\sum_i\int_{I_i}(x-x_i)^2\,\dd\nu_j(x)
 \quad\text{satisfies}\quad
 |E_{j+1}-E_j|\le C(j+1)b^{-2(j+1)}
\]
with one constant $C$ for all sufficiently large good $j$.

Along the subsequence giving $\nu$, all large indices are good
and $E_j\to0$, since the interval endpoints carry no mass. Choose such a $J$ with $E_J<r^2/2$ and the sum
of the error bounds from $J$ on less than $r^2/2$. If $j$ is good and $E_j<r^2$, each atom
of $\nu_j$ in $I_i$ lies in $K_i$, so $\nu_j(I_i)=m_i$.
The zeroth moment identity gives $\nu_{j+1}(I_i)=m_i$.
Inductively the cumulative error bound gives $E_{j+1}<r^2$,
so all $m_i$ points in $I_i$ at the next scale
are in $K_i$. Thus $j+1$ is good and the estimate continues
indefinitely. The gap assertion also excludes any other points
in the fundamental interval.

\smallskip
\noindent\emph{Control of the variance.}
The bounds on $|E_{j+1}-E_j|$ are now summable over the entire
tail. The original subsequence tends to zero in $E_j$, so the full
sequence has limit zero. The means
$c_i=m_i^{-1}\int_{I_i}x\,\dd\nu_j(x)$ are constant for $j\ge J$
by the first moment identity, and $E_j\to0$ forces $c_i=x_i$.
Summing the bounds from $j$ onwards gives
\[
 \int_{I_i}(x-c_i)^2\,\dd\nu_j\le E_j
 \ll\sum_{l>j} l b^{-2l}\ll j b^{-2j}.
\]
Multiplication by $b^{2j}$ proves the claim for the offsets.
\end{proof}

\section{The exact error at the critical scale}\label{cost}

In the grouping of Proposition~\ref{groups}, write
\begin{equation}\label{energy}
 U_j=\sum_{i=1}^h\sum_{\ell=1}^{m_i}d_{ij\ell}^2,\qquad
 \Lambda=\limsup_{N\to\infty}\frac{1}{N}\sum_{j=J}^N U_j.
\end{equation}
Thus $U_j$ adds the squared deviations from the mean of each
individual group at level $j$.

\begin{theorem}[Critical error formula]\label{exact}
Suppose \eqref{bounded} holds. Then $\Lambda<\infty$ and
\begin{equation}\label{exacteq}
 \limsup_{s\downarrow0}\frac{k+as-D(s)}{\scale(s)}
 =\limsup_{s\downarrow0}\frac{|D(s)-k-as|}{\scale(s)}
 =\frac{b^2-1}{2\log b}\Lambda .
\end{equation}
Conversely, suppose the tail of $A$ has the form \eqref{offset}
with fixed centres and multiplicities as in Proposition~\ref{groups},
zero offset sums in each group and $\sum_{j=J}^N U_j=O(N)$.
Then \eqref{bounded} holds with $k=\sum_i m_i$ and some $a\in\R$,
and \eqref{exacteq} follows.
\end{theorem}

\begin{proof}
Under either hypothesis $U_j=O(j)$. In the forward direction
this follows from Proposition~\ref{groups}. Increase $J$ so that
$|d_{ij\ell}|\le c_i b^j/2$. Write $F_0$ for the sum over the
finitely many elements of $A$ below $u b^J$. The zero offset sums give
\begin{align}
 F(s)&=F_0(s)+\sum_i m_i\sum_{j\ge J}\ee^{-sc_i b^j}+R(s),\label{split}\\
 R(s)&=\sum_{i,j,\ell}\ee^{-sc_i b^j}
       \big(\ee^{-sd_{ij\ell}}-1+sd_{ij\ell}\big).\label{excess}
\end{align}
Here the indices in the triple sum range over
$1\le i\le h$, $j\ge J$ and $1\le\ell\le m_i$.
Taylor's integral remainder gives
\[
 W(s)=\frac{R(s)}{s^2}
 =\sum_{i,j,\ell}d_{ij\ell}^2
  \int_0^1(1-t)\exp\{-s(c_i b^j+t d_{ij\ell})\}\,\dd t .
\]
Thus $W$ is nonnegative and nonincreasing. There are
constants $0<c<C$ such that
\begin{equation}\label{sandwich}
 \frac12\sum_{j\ge J} U_j\ee^{-Cs b^j}
 \ \le W(s)\le\
 \frac12\sum_{j\ge J} U_j\ee^{-cs b^j}.
\end{equation}
We first show, allowing infinite values, that
\begin{equation}\label{window}
 \limsup_{s\downarrow0}\frac{W(s)}{\log(1/s)}
      =\frac{\Lambda}{2\log b}.
\end{equation}
Set $v=\log_b(1/s)$ and $N=\lfloor v+\sqrt v\rfloor$.
The upper tail with $j=N+l$, $l\ge1$, is bounded by a constant times
$\sum_{l\ge1}(N+l)\exp(-c b^{\sqrt v+l-1})=o(1)$.
The first $N-J+1$ terms are bounded by $\frac12\sum_{j=J}^N U_j$,
and $N/v\to1$. For the reverse inequality take $s=b^{-N}/N$.
The lower weights in \eqref{sandwich} are at least $\ee^{-C/N}$
for $j\le N$ and $\log(1/s)\sim N\log b$.

Since $U_j=O(j)$, the same upper estimate yields
$W(s)=O(1+\log^2(1/s))$ and $R(s)=o(s)$. Telescoping \eqref{split} gives
\[
 D(s)=H(s)+R(s)-R(bs),\qquad
 H(s)=F_0(s)-F_0(bs)+\sum_i m_i\ee^{-s c_i b^J}.
\]
The analytic function $H$ has expansion $k+as+O(s^2)$, with
$k=\sum_i m_i$ and $a=H'(0)$. Under \eqref{bounded} these
coefficients agree with the prescribed ones. In the converse
direction \eqref{window} and $\Lambda<\infty$ now imply
\eqref{bounded}.

Let $M$ denote the first limsup in \eqref{exacteq}. It is finite
by \eqref{bounded}. For any $\eta>0$ and all sufficiently small $t>0$,
\[
 R(bt)-R(t)=H(t)-D(t)\le(M+\eta)\scale(t).
\]
Sum at $t=s/b^l$ for $l\ge1$ and use $R(0+)=0$ to obtain
\[
 W(s)\le(M+\eta)\sum_{l\ge1}b^{-2l}
      \big(\log(1/s)+l\log b\big).
\]
It follows from \eqref{window} that $\Lambda$ is finite and
$M\ge (b^2-1)\Lambda/(2\log b)$. Finally, $0\le W(bs)\le W(s)$
and $b\ge2$ give
\[
 \frac{|D(s)-k-as|}{s^2}
 \le |b^2W(bs)-W(s)|+O(1)
 \le (b^2-1)W(s)+O(1).
\]
Equation \eqref{window} gives the matching upper bound.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{sharp}]
We may assume the absolute limsup in \eqref{gap} is finite.
Then $D(s)\to k$ and Lemma~\ref{blowup} gives $k>0$ since
$A\dif bA$ is infinite. Thus \eqref{bounded} holds. If every
$m_i=1$, all offsets vanish and the tail consists of exact
progressions, a contradiction. Fix a group with $m_i>1$.

Two distinct integers have sum of squared deviations at least $1/2$.
For even $b$ the mean of a pair is an integer once $j>J$, since it is
$b$ times the preceding integer or half-integer mean. The sum is then
at least two. For three or more points, the extremes differ by at
least two, and their squared deviations alone sum to at least two.
Consequently $U_j\ge v_b$ for all sufficiently large $j$. Apply
Theorem~\ref{exact} with $\Lambda\ge v_b$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Integrality follows from Lemma~\ref{blowup}. The lower bound just
proved gives (1) $\Rightarrow$ (2). On each chain
$\{m b^j:j\ge0\}$ with $b\nmid m$, every change in membership,
including an initial value one, contributes a point to $A\dif bA$.
Thus (2) gives only finitely many occupied chains, each eventually
constant in membership. This proves (3). Each infinite chain
starting at $c$ contributes $\ee^{-cs}$, and each finite insertion
or deletion contributes $\pm(\ee^{-ns}-\ee^{-bns})$. This proves
(1), the count of the chains and the claim about the coefficients.
\end{proof}

\subsection*{Equality examples}
For even $b$ take $(c,\delta)=(4,1)$, and for odd $b$ take
$(c,\delta)=(9/2,1/2)$. In both cases put
\[
 A=\{c b^j-\delta,\ c b^j+\delta:j\ge0\}.
\]
These are distinct positive integers. For all large $j$, multiplication
by $b$ takes the pair to offsets $\pm b\delta$ from $c b^{j+1}$,
missing the next pair and all other pairs. Thus $A\dif bA$ is infinite.
For $Q(s)=\sum_{j\ge0}\ee^{-sc b^j}$ we have
\[
 Q(s)=\frac{\log(1/s)}{\log b}+O(1).
\]
Indeed the errors in replacing the terms with $scb^j\le1$ by one
have bounded sum, as does the remaining tail. Therefore
\begin{align*}
 D(s)&=2\cosh(b\delta s)\ee^{-cs}
       +2\big(\cosh(\delta s)-\cosh(b\delta s)\big)Q(s)\\
     &=2-2cs-\frac{(b^2-1)\delta^2}{\log b}\scale(s)+O(s^2).
\end{align*}
Since $\delta^2=v_b/2$, this completes Theorem~\ref{sharp}.
In particular, a first derivative at the endpoint alone permits
infinitely many failures of exact dilation.

\subsection*{Alternating deviations}
At $b=2$, take the pairs $4\cdot2^j\pm\delta_j$, $j\ge0$, where
$\delta_j=1$ for even $j$ and $\delta_j=2$ for odd $j$.
Their sums agree with those in the opening example. For instance,
$u=11/4$ puts each pair in its own interval $[u2^j,u2^{j+1})$.
The values of $U_j$ alternate between $2$ and $8$. Thus $\Lambda=5$,
$k=2$ and $a=-8$ by the telescoping expression for $H$ with the
sum starting at zero. Theorem~\ref{exact} gives $15/(2\log2)$
for both upper limits in \eqref{exacteq}.

\section{Twin-prime centres}\label{twins}

Write $\mathcal T=\{m\ge6:m-1\text{ and }m+1\text{ are prime}\}$,
omitting the pair $(3,5)$. The inverse-image problem in
\cite{centres} detects centres beyond an arbitrary cutoff by a jump
in a length derivative. Here we study the generating series of the
centres themselves. Throughout this section $b=2$.

\begin{corollary}\label{twin}
The set $\mathcal T$ is finite if and only if
$D_{\mathcal T}(s)=k+as+o(\scale(s))$ for some real $k,a$.
If $\mathcal T$ is infinite, then for all real $k,a$,
\begin{equation}\label{twinbound}
 \limsup_{s\downarrow0}
 \frac{|D_{\mathcal T}(s)-k-as|}{\scale(s)}
 \ \ge\ \frac{432}{\log 2}.
\end{equation}
\end{corollary}

Each centre is divisible by six, since both neighbours are primes
greater than three. Put $B=\{m/6:m\in\mathcal T\}$. For all sufficiently
large $x\in B$, the integers $6x\pm1$ are primes greater than seven.
Since $6\equiv1\pmod5$ and $6\equiv-1\pmod7$, this gives
\begin{equation}\label{forbid}
 x\not\equiv\pm1\pmod5,\qquad x\not\equiv\pm1\pmod7 .
\end{equation}

The next estimate uses the evolution of the sum within a single
group. In particular, a triple with small squared deviations
forces larger deviations within three consecutive levels.

\newpage
\begin{lemma}[Three consecutive levels]\label{three}
Let three sets of $r\ge2$ distinct integers each satisfy
\eqref{forbid} at every point. Suppose their sums are $S,2S,4S$,
and, when $r=2$, their means are integers. If $V_i$ denotes the
sum of squared deviations from the mean of the $i$th set, then
$V_1+V_2+V_3\ge24$.
\end{lemma}
\begin{proof}
The allowed residues modulo five are $0,2,3$. For a pair $y\pm d$
with integer mean and $d>0$, the cost is $2d^2$. If the first
mean is divisible by five, so are the next two, and $d\ge2$ at
every level. Otherwise one of the first two means is $\pm2$ modulo
five. At that level both points can be allowed only if $5\mid d$,
so its cost alone is at least $50$.

For span $w$ the two extreme points contribute at least $w^2/2$.
Four or more allowed points have span at least four. This proves
the result for $r\ge4$.

For $r=3$, three consecutive integers are impossible modulo five.
If some $V_i<8$, its triple has span three, so it is a translate of
$(0,1,3)$ or $(0,2,3)$. Both shapes have cost $14/3$, the minimum
over the allowed triples. The restrictions on the translation $a$
and on the sum $S_i$ are
\[
\begin{array}{c|c|c|c}
\text{shape before translation}&a\bmod5&a\bmod7&S_i\bmod7\\\hline
(0,1,3)&2&2,4&2,3\\
(0,2,3)&0&0,2&4,5
\end{array}
\]
In particular $5\mid S_i$ and $3\nmid S_i$. Both properties hold
for all three sums because doubling is invertible modulo five and
three. The nonzero doubling orbits modulo seven are
$\{1,2,4\}$ and $\{-1,-2,-4\}$. Thus one sum is $0$ or $\pm1$
modulo seven, excluding both shapes in the table at that level.

At this level span four would force the endpoints to be $3,2$
modulo five and the interior point to be $0$ modulo five. The three
points would then be equally spaced, giving a sum divisible by three.
For span five the endpoints have a common residue $t$ modulo five
and the interior point must have residue $-2t$. If $t=\pm2$ this
residue is forbidden, and if $t=0$ it cannot occur in the interior.
Hence the span is at least six. The total cost is at least
$18+2(14/3)=82/3>24$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{twin}]
No complete doubling chain lies in $\mathcal T$. Indeed, for
$m\in\mathcal T$ the odd prime $p=m-1$ divides $2^{p-1}m-1$
by Fermat's little theorem, and the latter integer exceeds $p$.
Thus $B$ also contains no complete doubling chain.

Suppose $\mathcal T$ is infinite. We have
$D_{\mathcal T}(s)=D_B(6s)$ and $\scale(6s)/\scale(s)\to36$.
It suffices to prove a bound of $12/\log2$ for $B$ with slope $a/6$.
If the corresponding absolute upper limit is finite, Lemma~\ref{blowup}
gives $k>0$ and Proposition~\ref{groups} applies to $B$.
There must be a group of multiplicity at least two, since a singleton
group would give a complete doubling chain. Fix such a group.
Its sums double at successive levels. For a pair, the mean is an
integer after the first level. All sufficiently late levels obey
\eqref{forbid}. Applying Lemma~\ref{three} in disjoint blocks of
three levels gives $\sum_{j=J}^N U_j\ge8N-O(1)$. By
Theorem~\ref{exact} the upper limit for $B$ is at least
$3\cdot8/(2\log2)$, as required. If $\mathcal T$ is finite, its
finite exponential sum gives an error $O(s^2)$ after the linear term.
\end{proof}

The general bound for $B$ from Theorem~\ref{sharp} alone would give
$36C_2=108/\log2$ for the centres. The factor of four in
\eqref{twinbound} uses both exclusions in \eqref{forbid}.
The pairs $35\cdot2^j\pm2$ satisfy these exclusions and have cost
eight at every level. They show sharpness of the three-level estimate
under those restrictions alone. The optimal bound for actual centres
and the infinitude of twin primes remain open.

\newpage
\section*{Computational supplement}
The directory \texttt{anc/} contains three Python scripts and their
matching text outputs. Each script uses the standard library.
The script \texttt{check.py} tests the extremal examples at
$b=2,3,4,5$ and the effect of finite changes.
The script \texttt{check\_critical.py} compares the two sets in
Section~\ref{intro} and the alternating example in Section~\ref{cost}
by direct exponential summation at two working precisions.
The script \texttt{check\_residues.py} checks the short spans in
Lemma~\ref{three} and enumerates the possible sums modulo $105$.
The computations give finite checks. The proofs of the asymptotic
claims are independent of them.

For the examples with $b=2$, put $s_N=2^{-N}$ and let
$E_N=(2-8s_N-D(s_N))/\scale(s_N)$. The combination
$2E_{256}-E_{128}$ cancels an error term proportional to $1/N$.
The table compares direct sums with the upper limits in
\eqref{exacteq}, rounded to six decimal places.
\[
\begin{array}{lrrrr}
\toprule
\text{Set}&\Lambda&E_{256}&2E_{256}-E_{128}&3\Lambda/(2\log 2)\\
\midrule
A&0&-0.095804&0.000000&0.000000\\
B&2&4.175936&4.328085&4.328085\\
\text{Alternating deviations}&5&10.562419&10.820213&10.820213\\
\bottomrule
\end{array}
\]

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on the radial behaviour of generating functions and the multiplicative structure of integer sets in the series Complex Geometry of Integers. He approved the inclusion of the comparison of doubling sequences, the critical error formula and the three-level estimate for twin-prime centres.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, including the derivation of the critical error formula and the congruence argument for twin-prime centres. They prepared the verification scripts and generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}